\documentclass[11pt,letterpaper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype,booktabs,graphicx}
\usepackage[hmargin=1in,vmargin=0.90in]{geometry}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{27,46,135}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\hypersetup{pdfstartview=FitH}
\pdftrailerid{}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\E}{\mathbb E}
\newcommand{\code}[1]{\texttt{#1}}
\allowdisplaybreaks[2]
\title[The Price of Fixed Point]{The Price of Fixed Point:\\ Von Neumann and Goldstine's Missing $\sqrt n$}
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\date{30 December 2026.\quad DOI \href{https://doi.org/10.5281/zenodo.25777489}{10.5281/zenodo.25777489}}
\newcommand{\smin}{\sigma_{\min}}
\newcommand{\smax}{\sigma_{\max}}
\newcommand{\R}{\mathbb R}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\fix}{\rho_{\mathrm{fix}}}
\newcommand{\flo}{\rho_{\mathrm{fl}}}
\newcommand{\RN}{\operatorname{RN}}
\newcommand{\norm}[1]{\lVert#1\rVert}
\edef\archivefile{\detokenize{The Price of Fixed Point: Von Neumann and Goldstine's Missing √n.zip}}
\IfFileExists{\archivefile}{%
  \immediate\pdfobj stream attr {/Type /EmbeddedFile /Params << /Size \pdffilesize{\archivefile} >>} file {\archivefile}%
  \edef\efstream{\the\pdflastobj}%
  \immediate\pdfobj{<< /Type /Filespec /F <FEFF0054006800650020005000720069006300650020006F006600200046006900780065006400200050006F0069006E0074003A00200056006F006E0020004E00650075006D0061006E006E00200061006E006400200047006F006C0064007300740069006E0065002700730020004D0069007300730069006E00670020221A006E002E007A00690070> /UF <FEFF0054006800650020005000720069006300650020006F006600200046006900780065006400200050006F0069006E0074003A00200056006F006E0020004E00650075006D0061006E006E00200061006E006400200047006F006C0064007300740069006E0065002700730020004D0069007300730069006E00670020221A006E002E007A00690070> /EF << /F \efstream\space 0 R >> >>}%
  \edef\effile{\the\pdflastobj}%
  \pdfnames{ /EmbeddedFiles << /Names [<FEFF0054006800650020005000720069006300650020006F006600200046006900780065006400200050006F0069006E0074003A00200056006F006E0020004E00650075006D0061006E006E00200061006E006400200047006F006C0064007300740069006E0065002700730020004D0069007300730069006E00670020221A006E002E007A00690070> \effile\space 0 R] >> }}{}
\hypersetup{pdfproducer={},pdfcreator={},pdftitle={},pdfauthor={},pdfsubject={},pdfkeywords={}}
\begin{document}
\begin{abstract}
In 1947 John von Neumann and Herman Goldstine estimated the extreme singular values of a scaled random matrix as $\sqrt n$ and $1/\sqrt n$. For Gaussian input under the exact-square version of their normalization we show that both estimates are too large by a factor of order $\sqrt n$. The errors cancel in the condition number but change a preliminary precision test from a cube-root to a fourth-root scale. We determine what the normalization costs when only the input is rounded and the inverse is then computed exactly. For a scaled matrix $A=\sqrt c\,G$ and fixed-point step $u$, the spectral residual is asymptotic in probability to $\sqrt n\,u/(\sqrt{12}\,\smin(A))$. For $b$ binary significant bits the same formula holds with $u$ replaced by $\gamma\sqrt c\,2^{-b}$, where $\gamma=1.47358$ to five decimal places. These equivalents hold even when $n^{3/2}u$ or $n2^{-b}$, respectively, stays of constant order. At equal bit counts the log residual ratio is $\frac12\log_2 n$ bits plus a scale-dependent correction of at most $0.56$ bit in magnitude with probability tending to one. We also correct a Gaussian tail bound in the 1951 sequel and give a well-conditioned example with identical rounding errors.
\end{abstract}
\maketitle

\section{Introduction}

How much precision is lost before the first step of an inversion? In their 1947 fixed-point design, John von Neumann and Herman Goldstine~\cite{I} controlled the sums of squares along all rows and columns. They formed these sums with rounded products. We isolate the effect of the scale by first using exact squares and choosing the largest admissible power of two. A typical entry of the scaled Gaussian matrix is then of order $1/\sqrt n$. About $\frac12\log_2 n$ places after the binary point precede its first significant digit. An entrywise range restriction alone would permit a different scale.

Let $G$ have independent standard normal entries, $A$ be its scaled version and $D$ the result of rounding $A$ to a grid of step $u$. Suppose that all subsequent arithmetic is exact. We measure the error by the spectral norm of the residual $AD^{-1}-I$. For $n^{3/2}u$ bounded it is asymptotic in probability to
\[
 \frac{\sqrt n\,u}{\sqrt{12}\,\smin(A)}
\]
and hence of order $n^{3/2}u$ in probability. With $b$ significant bits the corresponding order is $n2^{-b}$ when this quantity is bounded. What requires proof is that the rounding error has a predictable size in the directions most amplified by inversion. At the precision relevant to a fixed tolerance, the error matrix can be as large in norm as the least singular value. A norm perturbation bound alone then fails to give even the leading constant.

\begin{figure}[t]
\centering
\includegraphics{bits.pdf}
\caption{Precision for a median residual of one per cent. Circles and squares extrapolate the measured fixed-point and floating-point medians $r$ at $30$ bits by $30+\log_2(r/0.01)$. These are fractional precision equivalents, excluding sign and exponent. The band and dashed line give the asymptotic benchmarks in Section~\ref{sec:results}. The width of one bit comes from the power-of-two scale.}\label{fig:bits}
\end{figure}

The two estimates in \S7.8 of~\cite{I} have the usual orders for the unscaled matrix. Section~\ref{sec:1947} explains why the missing scale cancels in one estimate of attainable matrix order but affects a separate hypothesis. The storage calculation gives the cost of this normalization for direct inversion of the stored matrix. It makes no optimality claim over encodings or algorithms.

Fixed point has not gone away. It is common in low-precision and analogue hardware, where linear solvers are again being built~\cite{ZKLP}, and fixed-point representations now carry double-precision matrix products on accelerators~\cite{BCG}.

\subsection*{What is not measured}
An elimination in finite precision incurs further errors. We count fractional places in fixed point and significant bits (including the leading bit) in floating point. Neither count includes a sign. The floating-point model allows all exponents. With probability tending to one every $|G_{ij}|$ lies between $n^{-4}$ and $n$, by the bounded density, a Gaussian tail bound and a union bound. Since $cn$ stays in a compact subinterval of $(0,\infty)$ with high probability, $O(\log\log n)$ bits would suffice for the exponent on this event.

\section{Results}\label{sec:results}

Let $G$ have $n^2$ independent standard real normal entries, $n\ge2$, and put
\[
 S=\smin(G)^2,\qquad T=\norm{G}_F^2,\qquad
 L=\max\Bigl\{\max_i\sum_jG_{ij}^2,\ \max_j\sum_iG_{ij}^2\Bigr\},\qquad R=0.99 .
\]
Almost surely there is a unique power of four $c$ with $R/4<cL\le R$. Put $A=\sqrt c\,G$. This is our exact-square analogue of (7.3$_I$) of~\cite{I}. A chi-square tail bound and a union bound give $L/n\to1$ in probability, so $cn$ lies in $[R/4,R]$ up to $o_{\Prob}(1)$. We write $X_n\asymp_{\Prob}a_n$ for tightness of both $X_n/a_n$ and its reciprocal. All limits below are as $n\to\infty$.

For $u>0$ let $D$ be obtained from $A$ by rounding every entry to the nearest multiple of $u$. For an integer $b\ge1$ let $F$ be obtained by rounding every entry to the nearest number with $b$ significant bits, that is, of the form $\pm m2^{e-b}$ with integers $e$ and $2^{b-1}\le m<2^b$. Put
\[
 \fix=\norm{AD^{-1}-I},\qquad \flo=\norm{AF^{-1}-I},
\]
with the value $\infty$ if the rounded matrix is singular. We use zero for a zero input. Midpoint ties have probability zero even after scaling, since there are only countably many possible scales. All equivalences are in probability, with singular outcomes counted as failures.

\begin{theorem}[Fixed point]\label{thm:fix}
If $u=u_n>0$ satisfies $n^{3/2}u_n=O(1)$, then
\[
 \fix\Big/\frac{\sqrt n\,u}{\sqrt{12}\,\smin(A)}\ \longrightarrow\ 1\quad\text{in probability.}
\]
\end{theorem}

For the floating-point law let $g$ be a standard normal variable, let $e(g)$ be the integer with $2^{e(g)-1}\le|g|<2^{e(g)}$, and put
\[
 \gamma=\bigl(\E\,4^{e(g)}\bigr)^{1/2}=1.4735\ldots,\qquad \log_2\gamma=0.559\ldots
\]

\begin{theorem}[Floating point]\label{thm:float}
If $b=b_n$ satisfies $n2^{-b_n}=O(1)$, then
\[
 \flo\Big/\frac{\gamma\sqrt c\,\sqrt n\,2^{-b}}{\sqrt{12}\,\smin(A)}\ \longrightarrow\ 1\quad\text{in probability.}
\]
\end{theorem}

By Theorem~\ref{thm:sizes} below, $n\,\smin(A)$ is bounded above and below in probability. So $\fix$ is of order $n^{3/2}u$. Since $\sqrt c$ is of order $1/\sqrt n$, $\flo$ is of order $n2^{-b}$. The singular value is the same in both theorems and drops out of the quotient.

\begin{corollary}[The price of fixed point]\label{cor:price}
Set $u=2^{-b}$ and suppose $n^{3/2}2^{-b}=O(1)$. Then $\gamma\sqrt c\,\fix/\flo\to1$ in probability. On outcomes with finite positive residuals the continuous bit equivalent $\Delta=\log_2(\fix/\flo)$ satisfies
\[
 \Delta=\tfrac12\log_2n-\tfrac12\log_2(cn)-\log_2\gamma+o_{\Prob}(1).
\]
With probability tending to one, $-0.56<\Delta-\frac12\log_2 n<0.46$.
\end{corollary}

\begin{proof}
Divide the two equivalents on the same input and use continuity of the logarithm at one. The interval for the correction has endpoints $-\frac12\log_2 R-\log_2\gamma$ and one more, up to $o_{\Prob}(1)$. They are approximately $-0.552075$ and $0.447925$. For example, sum $2\cdot4^j[\Phi(2^j)-\Phi(2^{j-1})]$ for $-20\le j\le5$, where $\Phi$ is the normal cdf. The omitted terms are bounded by $4^{-20}+4\E[g^2\mathbf1_{\{|g|\ge32\}}]$. On $[0,8]$ one may integrate the Taylor series for $e^{-x^2/2}$ through degree $400$ with error at most $8\cdot32^{201}/201!$ and bound the remaining Gaussian tails by Mills' inequality. The rational check in \code{constant.py} uses the same expansion through $8$ and bounds the full tail beyond $8$. It gives $1.4735793590<\gamma<1.4735793591$.
\end{proof}

One extra fractional place halves the leading fixed-point residual. The equivalent $\Delta$ compares two residuals at the same precision. Rounding a real precision target up to a whole number of places can add nearly one bit. No monotonicity of individual sample residuals is assumed.

\begin{corollary}[Threshold]\label{cor:threshold}
Suppose $n\sqrt{\log n}\,u_n\to0$. Then $\fix\to0$ in probability if and only if $n^{3/2}u_n\to0$.
\end{corollary}

\subsection*{A fixed tolerance}
Write $W_n=\sqrt n\,\smin(G)$. By \eqref{eq:gap} and $X/n\to1$ in probability, $W_n$ converges in law to $W$ with $\Prob(W>x)=e^{-x^2/2-x}$ for $x\ge0$. Thus on any subsequence with $cn\to\alpha$ in probability and $n^{3/2}u\to\xi>0$, Theorem~\ref{thm:fix} gives
\[
 \fix\ \Longrightarrow\ \frac{\xi}{\sqrt{12\alpha}\,W}.
\]
Likewise if $n2^{-b}\to\zeta>0$, then $\flo\Longrightarrow\gamma\zeta/(\sqrt{12}\,W)$ without a scale assumption. These are limits for the respective experiments, which can use different precisions. For $w_*=\sqrt{1+2\log2}-1$, the median of $W$, the continuous precision targets at median tolerance $\eta>0$ are therefore
\[
 \tfrac32\log_2 n-\tfrac12\log_2\alpha-\log_2(\sqrt{12}\,\eta w_*),
 \qquad \log_2 n+\log_2\!\bigl(\gamma/(\sqrt{12}\,\eta w_*)\bigr).
\]
Here is a direct justification of the distribution and median steps. Let $Y_n$ denote the residual and $p$ its positive limiting numerator, either $\xi/\sqrt{12\alpha}$ or $\gamma\zeta/\sqrt{12}$. We may give $Y_n$ any finite value at singularity, since the probability of this event tends to zero. For $t>0$ and $0<d<p$, put $e_n=\Prob\{|Y_n W_n-p|\ge d\}$. Then
\[
 \Prob\{W_n\ge(p+d)/t\}-e_n\le\Prob\{Y_n\le t\}
 \le\Prob\{W_n\ge(p-d)/t\}+e_n .
\]
The storage equivalent gives $e_n\to0$. Letting $d\downarrow0$ after $n\to\infty$ gives the cdf $e^{-(p/t)^2/2-p/t}$. At fixed positive points on either side of $p/w_*$ the limiting cdf lies strictly on opposite sides of $1/2$, trapping every median. Restoring the value $+\infty$ changes each finite cdf value by $o(1)$. At a switch between scales, bound $cn$ between $R/4-\epsilon$ and $R+\epsilon$ with probability tending to one and let $\epsilon\downarrow0$. This gives the band in Figure~\ref{fig:bits} without independence of $c$ and $W_n$ or a unique limiting median at a switch.

As a direct check, at $n=64,128,256$ we used $2{,}000$, $600$ and $250$ fresh matrices. At $15,16,18$ fractional places respectively, the three sample medians were all about $1.66\%$. Adding one place gave $0.832\%$, $0.815\%$ and $0.845\%$. At $12,13,14$ significant bits the medians were $1.21\%$, $1.18\%$ and $1.22\%$. One more bit gave $0.604\%$, $0.594\%$ and $0.604\%$. These checks use actual rounding at each precision.

\subsection*{Two condition numbers}
The laws can be read as statements about condition numbers. Let $\kappa=\smax(G)/\smin(G)$ and let $\kappa_D=\norm{G}_F/\smin(G)$, the scaled condition number studied by Demmel~\cite{D87,D88} and Edelman~\cite{E92}. In probability, $\norm{G}_F\sim n$ and $\smax(G)\sim2\sqrt n$. Theorems~\ref{thm:fix} and~\ref{thm:float} say that
\[
 \fix\approx\frac{\kappa_D\,u}{\sqrt{12\,cn}},\qquad \flo\approx\frac{\gamma\,\kappa\,2^{-b}}{2\sqrt{12}} .
\]
Fixed point responds to $\kappa_D$, floating point to $\kappa$. For a random matrix the two numbers differ by a factor of about $\sqrt n/2$, and that factor is the price, up to a constant.

\begin{table}[ht]
\caption{Sample statistics at finite $n$. The third and fourth columns give the mean of the quotient in Theorems~\ref{thm:fix} and~\ref{thm:float}, with its standard deviation. The last two give the mean of $\log_2(\fix/\flo)-\frac12\log_2n$ and of the prediction in Corollary~\ref{cor:price}. Both use $30$ bits. No singular outcomes were observed.}\label{tab:laws}
\centering
\begin{tabular}{rrcccc}
\toprule
 & & \multicolumn{2}{c}{Measured residual / predicted} & \multicolumn{2}{c}{Price minus $\frac12\log_2n$}\\
\cmidrule(lr){3-4}\cmidrule(lr){5-6}
$n$ & Trials & Fixed point & Floating point & Measured & Predicted\\
\midrule
$16$ & $4000$ & $0.999\ (0.166)$ & $0.944\ (0.185)$ & $+0.530$ & $+0.441$\\
$32$ & $4000$ & $1.001\ (0.122)$ & $0.969\ (0.129)$ & $+0.036$ & $-0.013$\\
$64$ & $2000$ & $1.001\ (0.088)$ & $0.985\ (0.089)$ & $+0.464$ & $+0.441$\\
$128$ & $1000$ & $0.997\ (0.062)$ & $0.991\ (0.062)$ & $-0.050$ & $-0.059$\\
$256$ & $400$ & $1.002\ (0.045)$ & $0.995\ (0.047)$ & $+0.451$ & $+0.441$\\
$512$ & $120$ & $1.002\ (0.032)$ & $0.996\ (0.029)$ & $-0.051$ & $-0.059$\\
$1024$ & $30$ & $1.002\ (0.033)$ & $0.997\ (0.021)$ & $+0.447$ & $+0.441$\\
\bottomrule
\end{tabular}
\end{table}

For $n\ge2$, each fixed grid gives a positive probability of singular storage (a tiny row can round to zero). Thus even a very small singularity probability precludes interpreting the fixed-point sample means as finite population expectations. The smaller sample sizes at large $n$ limit the precision of Table~\ref{tab:laws}. For a separate test near a scale switch we rounded $500$ matrices of order $192$ at $11$ fractional places and $8$ significant bits. The multipliers $2^{-5}$ and $2^{-4}$ occurred $265$ and $235$ times. The median residuals were $1.264$ and $0.626$. The medians of the ratios to the predictions were $0.986$ and $0.995$, respectively. A ratio near one therefore need not signal an accurate inverse.

\subsection*{The size of a scaled matrix}
The orders of magnitude come from the following theorem, which also settles the question of 1947.

\begin{theorem}[Sizes after scaling]\label{thm:sizes}\leavevmode
\begin{enumerate}
\item[(a)] The bound $\smax(A)>0.497$ always holds, and
\[
 \Prob\{\smax(A)>2.79\}\le e^{-n/8}+e^{-n^2/100}.
\]
\item[(b)] For every $x>0$,
\[
 \Prob\{\smin(A)\ge x/n\}\le e^{-2x^2/5}+e^{-n^2/100},\qquad
 \Prob\{\smin(A)\le x/n\}\le 3x+5x^2+2n\,e^{-3n/20}.
\]
\item[(c)] $\smax(A)/\smin(A)=\smax(G)/\smin(G)$.
\end{enumerate}
\end{theorem}

\section{Proofs}\label{sec:proofs}

Throughout, $C$ is an absolute constant that may change from line to line.

\subsection*{Theorem~\ref{thm:sizes}}
We use three facts about $G$. First, let $H$ have $m$ independent standard Gaussian columns in $\R^n$, $1\le m\le n$. We need only
\begin{equation}\label{eq:ds}
 \Prob\{\smax(H)^2\ge 25n/4\}\le e^{-n/8}.
\end{equation}
Davidson and Szarek~\cite[Theorem II.13]{DS} give general bounds at $\sqrt n\pm\sqrt m$ with a deviation parameter. We give direct proofs of \eqref{eq:ds} and the weaker rectangular estimate \eqref{eq:intermediate} used here.

For $x\ne0$ define $Z(H,x)=\exp(3\norm{H^t x}^2/(8\norm x^2))$ and set $Z(H,0)=1$. For fixed nonzero $x$ the $m$ normalized inner products are independent standard normals, giving $\E_H Z(H,x)=2^m$. Let $x$ now be an independent standard normal vector. If $b=Hu$ with $\norm u=1$, then
\[
 \frac38\,\frac{\norm{H^t x}^2}{\norm x^2}
 \ge\frac32\bigl(\langle x,b\rangle-\norm x^2\bigr)
 \quad(x\ne0),
\]
by Cauchy--Schwarz and $(\langle x,b\rangle-2\norm x^2)^2\ge0$. Integrating the exponential on the right by completing squares gives $2^{-n}\exp(9\norm b^2/32)$. Thus on $\{\smax(H)^2\ge a\}$ the conditional mean $\E_x Z(H,x)$ is at least $2^{-n}e^{9a/32}$. Markov's inequality and integration in the opposite order yield
\[
 \Prob\{\smax(H)^2\ge a\}\le 2^{m+n}e^{-9a/32}.
\]
Taking $a=25n/4$ and using $\log 2<3/4$ proves \eqref{eq:ds}.

Second, $T$ has a chi-square distribution with $n^2$ degrees of freedom and each squared row or column norm has one with $n$. Markov's inequality applied to $e^{-T/8}$ and to $e^{V/4}$ for each such squared norm $V$ gives
\begin{equation}\label{eq:chi}
 \Prob\{T\le0.8n^2\}\le(0.8\,e^{0.2})^{n^2/2}\le e^{-n^2/100},\qquad
 \Prob\{L\ge2n\}\le2n\,(2/e)^{n/2}\le2n\,e^{-3n/20}.
\end{equation}
Third, let $X$ have a chi-square distribution with $n$ degrees of freedom. For $t>0$,
\begin{equation}\label{eq:gap}
 g_n(t):=\Prob\{S\ge t\}=e^{-nt/2}\,\E e^{-\sqrt{tX}} .
\end{equation}
This is a form of Edelman's law for the smallest eigenvalue~\cite{E88,E89}, derived in Section~\ref{sec:rates}. It gives $g_n(t)\le e^{-nt/2}$. Jensen's inequality, used twice, gives $\E e^{-\sqrt{tX}}\ge e^{-\sqrt{nt}}$, and therefore
\begin{equation}\label{eq:small}
 1-g_n(t)\le nt/2+\sqrt{nt}.
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:sizes}]
(a) Some row or column of $A$ has squared length greater than $R/4$, so $\smax(A)>\sqrt R/2>0.497$. For the upper bound, $c\le R/L$ and $L\ge T/n$. Outside the events in \eqref{eq:ds} with $m=n$ and in the first part of \eqref{eq:chi}, $\smax(A)\le\frac52\sqrt n\,\sqrt{R/(0.8n)}<2.79$.

(b) Suppose $\smin(A)\ge x/n$. Then $S\ge x^2/(cn^2)\ge x^2L/(Rn^2)$. If also $T>0.8n^2$, then $L>0.8n$ and $S\ge t$ with $nt=0.8x^2/R$. By \eqref{eq:gap} the probability is at most $e^{-nt/2}\le e^{-2x^2/5}$. Suppose $\smin(A)\le x/n$. Since $c>R/(4L)$, we have $S<4Lx^2/(Rn^2)$. If also $L<2n$, then $S<t$ with $nt=8x^2/R$, and \eqref{eq:small} bounds the probability by $(4/R)x^2+\sqrt{8/R}\,x\le5x^2+3x$. Part (c) is immediate.
\end{proof}

\subsection*{A comparison at the critical precision}

In this proof $A_0=B+E$ is the exact input, $B$ its rounded version and $E$ the storage error. We use $A_0=A$ for fixed point and $A_0=G$ for floating point. Write $a=\smin(A_0)$, $m=\smin(B)$, $M\ge\norm E$ and $\rho=\norm{EB^{-1}}$ when $m>0$. Order singular values from largest to smallest. Let $P,Q$ project onto the paired bottom $K$ right and left singular spaces of $B$, choosing the pairs consistently if there are ties. Put $h=1/\sigma_{n-K}(B)$ when this is finite.

\begin{lemma}\label{lem:key}
Suppose $1\le K<n$, $\sigma_{n-K}(B)>0$, $t>0$ and $d\ge0$. If for all $y\in\operatorname{ran}P$
\begin{equation}\label{eq:low}
 (1-d)t\norm y\le\norm{Ey}\le(1+d)t\norm y,\qquad
 \norm{QEy}\le dt\norm y,
\end{equation}
then
\begin{align}
 a&\le m+dt+M^2 h,\qquad
 m\le a+dt+(m+M)h(a+M),\label{eq:comp}\\
 (1-d)t&\le m\rho\le (1+d)t+Mhm\qquad(m>0).\label{eq:gain}
\end{align}
\end{lemma}
\begin{proof}
We give the construction explicitly to cover ties and singular $B$. Minimize $\norm{Bv}$ over the unit sphere, then repeatedly over the unit sphere orthogonal to the preceding choices. At each stage let $y$ belong to the current search space and be perpendicular to its minimizer $v$. The quadratic
\[
 \norm{B(v+sy)}^2-\norm{Bv}^2\norm{v+sy}^2
\]
is nonnegative for every real $s$ and vanishes at zero. Its linear coefficient is $2\langle Bv,By\rangle$, hence zero. The successive images are therefore orthogonal and their lengths are nondecreasing. Let $D$ span the first $K$ choices. If $B$ has gain at least $r>0$ on a subspace of dimension at least $n-K$, that subspace meets the span of the first $K+1$ choices nontrivially. The $(K+1)$st length is thus at least $r$. Consequently $B$ is injective on $D^\perp$, and $B(D^\perp)^\perp$ has dimension $K$. The projections onto $D$ and $B(D^\perp)^\perp$ give $P,Q$.

This construction gives $QB=BP$ and $\norm{(I-P)x}\le h\norm{Bx}$. Choose a unit right minimizer $v$ of $B$ in $\operatorname{ran}P$. Solve $Bz=-(I-Q)Ev$ on the complementary singular spaces. Then $Pz=0$, $\norm z\le hM$ and $\norm{v+z}\ge1$. Since $A_0(v+z)=Bv+QEv+Ez$, we obtain the first inequality even if $m=0$.

For a unit minimizer $x$ of $A_0$, $\norm{Bx}\le a+M$, so $m\le a+M$ and $\norm{(I-P)x}\le h(a+M)$. Hence
\[
 m(1-h(a+M))\le\norm{BPx}\le\norm{QA_0x}+\norm{QEPx}+M\norm{(I-P)x}.
\]
This proves the second inequality. Finally $\rho=\sup_{x\ne0}\norm{Ex}/\norm{Bx}$. Test $v$ for the lower bound. For the upper bound use $\norm{Ex}\le(1+d)t\norm x+Mh\norm{Bx}$.
\end{proof}

The comparison uses two different effects. The entire error on the small right singular space has size $t$, but its component in the small left singular space is negligible. In particular if $a>0$, $0<q\le1/4$ and
\begin{equation}\label{eq:budget}
 d\le q,\quad dt+(a+2M)h(a+M)\le qa,\quad Mh(a+M)\le qt,
\end{equation}
then $|m-a|\le qa$, $m>0$, $|m\rho-t|\le2qt$ and $|\rho a/t-1|\le4q$. For the last bound use $3q/(1-q)\le4q$. Thus it suffices that $d=o_{\Prob}(1)$, $M/t$ and $t/a$ are tight and $h(a+M)=o_{\Prob}(1)$.

\subsection*{A finite probability bound}
Fix $1\le K<n$, $t>0$, $C\ge1$, $0<q\le1/4$ and $\varepsilon>4q$. Put $\delta=q/[2(1+2C^2)]$. For random $A_0,B$, consider the following four events.
\begin{enumerate}
\item $a>0$ and $t\le Ca$.
\item On some subspace of dimension at least $n-K$, $A_0$ has gain at least $g$ for some $g>Ct$ with $a+Ct\le\delta(g-Ct)$.
\item $\norm{E}\le Ct$.
\item For some paired bottom spaces of $B$ of dimension $K$, \eqref{eq:low} holds with $d=\delta$.
\end{enumerate}
Write $r_i$ for the probability that event $i$ fails. Then
\[
 \Prob\{B\text{ singular or }|\rho a/t-1|\ge\varepsilon\}
 \le r_1+r_2+r_3+r_4 .
\]
Indeed, on the intersection, $B$ has gain at least $g-Ct$ on the subspace in the second event. Thus $h\le1/(g-Ct)$ by the variational principle. With $M=Ct$, \eqref{eq:budget} applies, so $B$ is invertible and the discrepancy is less than $\varepsilon$. The union bound gives the assertion without independence. In particular, suppose for every $\eta>0$ one can choose $C\ge1$ so that for every $\delta>0$ all four failure probabilities are eventually below $\eta$. Choosing $q$ first, then $C$ and finally the displayed $\delta$ proves that the probability on the left tends to zero.

\subsection*{Conditioning on a rounded matrix}
First take a deterministic input scale. Then the entries of $A_0$ are independent. Given $B$, the entries of $E$ are still independent because the rounding cells form a product. Put $U=\E(E\mid B)$ and $Z=E-U$. Suppose conditionally $|Z_{ij}|\le\beta$ and
\[
 \max_j\left|\frac{\sum_i\Var(Z_{ij}\mid B)}{ns^2}-1\right|\le\theta,\qquad t=s\sqrt n.
\]
With conditional probability at least $1-4e^{-K}$, \eqref{eq:low} holds with
\begin{equation}\label{eq:d}
 d=\theta+C\bigl((\beta/s)^2+\beta/s\bigr)\sqrt{K/n}+\norm U/t .
\end{equation}
Fix a rounded matrix of positive probability. The conditional law factors by restricting the product measure to a rectangle and dividing by its mass. On a cell contained in an interval of length $\beta$, centering leaves an error bounded by $\beta$, even if the stored value is off center. Fix a unit vector $y$ on the right and put $S_i=(Zy)_i/\beta$. Independence and centering give
\[
 \E(\norm{Zy}^2\mid B)=\sum_j y_j^2\sum_i\Var(Z_{ij}\mid B).
\]
Thus the expectation differs from $t^2$ by at most $\theta t^2$. In the following estimates all expectations are conditional on $B$.

For clarity we give the constants used in the formal proof. For centered $X$ with $|X|\le1$, $\E e^{uX}\le e^{u^2}$ by $e^v\le1+v+v^2$ on $[-1,1]$ when $|u|\le1$, and by $|u|\le u^2$ otherwise. Multiplying gives $\E e^{uS_i}\le e^{u^2}$. For an independent standard normal $g$, integration in the two orders gives
\[
 \E e^{S_i^2/8}=\E e^{gS_i/2}\le \E e^{g^2/4}=\sqrt2 .
\]
For $Y\ge0$ and $|u|\le1/16$, Taylor's inequality gives
$e^{uY}\le1+uY+2048u^2 e^{Y/8}$, using $Y^2\le1024e^{Y/16}$.
Hence for $Y=S_i^2$ we have $\E e^{u(Y-\E Y)}\le e^{4096u^2}$. Apply the exponential bound to both signs with $u=\sqrt K/(64\sqrt n)$. Independence of rows yields
\[
 \Prob\{|\norm{Zy}^2-\E\norm{Zy}^2|\ge1024\beta^2\sqrt{Kn}\mid B\}\le2e^{-15K}.
\]
For a unit vector $z$ on the left, the coefficients $z_i y_j$ have squared sum one. Applying the linear bound at $4\sqrt K$ gives
$\Prob\{|\langle z,Zy\rangle|\ge8\beta\sqrt K\mid B\}\le2e^{-16K}$.

A maximal $1/4$-separated subset of a unit sphere in dimension $K$ has at most $9^K$ points, by packing open balls of radius $1/8$ inside the ball of radius $9/8$. Use one such net for the centered symmetric quadratic form and two for the bilinear form~\cite[Ch.~4]{V}. Approximating both arguments costs at most half the restricted norm. A union bound over at most $81^K$ tests of each kind gives total failure probability at most $4e^{-K}$. Divide the squared-norm error by $t$ to bound the norm error, and restore $U$ by the triangle inequality. This proves \eqref{eq:d}. Bases can be chosen separately for each of the countably many rounded matrices.

\subsection*{Separating the remaining singular values}
The storage argument needs a lower bound on a large subspace. It need not locate the singular value close to its typical value. For the same $n$ by $m$ matrix $H$, write $p=m-1$. For any $d>0$,
\begin{equation}\label{eq:intermediate}
 \Prob\{m\,\sigma_m(H)^2<d\}\le m\,e^{1+d/2}\,2^{-(n-p)/2}.
\end{equation}
To prove this, let $D:\R^p\to\R^n$ be fixed and take $r>0$. Define
\[
 C_x(v)=\tfrac12\norm{x-Dv}^2+r\norm v^2,\qquad
 J(x)=\int_{\R^p}e^{-C_x(v)}\,dv.
\]
This integral is positive and finite, even for rank-deficient $D$. The identity
$C_x(v+w)+C_x(v-w)=2C_x(v)+2C_0(w)$, followed by the arithmetic--geometric mean inequality and integration in $w$, gives $J(x)\ge e^{-C_x(v)}J(0)$. For a standard Gaussian $x$, completing squares gives
\[
 \E J(x)=2^{-n/2}\int_{\R^p} e^{-\norm{Dv}^2/4-r\norm v^2}\,dv
 \le 2^{-(n-p)/2}J(0),
\]
where the last step uses $v=\sqrt2\,w$. Consequently
$\Prob\{\exists v:\ C_x(v)<l\}\le e^l2^{-(n-p)/2}$.

Suppose $\norm u=1$ and $m\norm{Hu}^2<d$. Choose $j$ maximizing $|u_j|$ and write $x$ for column $j$ and $D$ for the remaining columns. Taking $v_i=-u_i/u_j$ for $i\ne j$ gives $\norm v^2\le p$ and $\norm{x-Dv}^2<d$, since $u_j^2\ge1/m$. With $r=1/m$ we have $C_x(v)<1+d/2$. Apply the preceding bound for each fixed $j$ conditional on the other columns, then take the union. Conditioning on the maximizing index itself would invalidate the independence argument. This proves \eqref{eq:intermediate}.

Now let $K=\lceil n^{3/4}\rceil$, $m=n-K$ and $d=K/4$ for sufficiently large $n$. Use the first $m$ columns of $G$. Except on an event of probability at most $m e^{1+K/8}2^{-(K+1)/2}=o(1)$, the gain of $A_0=\lambda G$ on the corresponding coordinate subspace is at least $g=\lambda\sqrt{K/(4m)}$. Thus $B$ has gain at least $g-M$ there. In both models we will have $M=Ct$ with high probability. In the bounded regimes, $t=O(\lambda/\sqrt n)$ and $a\asymp_{\Prob}\lambda/\sqrt n$ by \eqref{eq:gap}--\eqref{eq:small}. Hence $g>M$ with high probability and
\[
 h(a+M)\le\frac{a+M}{g-M}=O_{\Prob}(K^{-1/2})=o_{\Prob}(1).
\]
The sharper Davidson--Szarek estimate gives $O_{\Prob}(n^{-3/4})$ here. Both rates suffice for \eqref{eq:budget}.

\subsection*{The Gaussian reduction}
For clarity we give a finite bound in which only the last two probabilities concern rounding. For a deterministic $\lambda>0$ put $A_0=\lambda G$ and allow $B$ to be any stored matrix on the same sample space. Retain $t,C,q,\varepsilon,\delta$ and $r_i$ from the finite probability bound, and put $m=n-K$. If $\ell,r,z>0$ satisfy
\[
 t\le C\lambda\ell,\qquad Ct<\lambda z,\qquad
 \lambda r+Ct\le(\lambda z-Ct)\delta,
\]
then
\begin{equation}\label{eq:risk}
\begin{split}
 &\Prob\{B\text{ singular or }|\rho a/t-1|\ge\varepsilon\}\\
 &\qquad\le n\ell^2/2+\sqrt n\,\ell+e^{-nr^2/2}
 +m\,e^{1+mz^2/2}\,2^{-(K+1)/2}+r_3+r_4 .
\end{split}
\end{equation}
Indeed, the first event holds if $\smin(G)\ge\ell$. The second holds if $\smin(G)<r$ and the selected block of $m$ columns has gain at least $z$. Apply \eqref{eq:small}, \eqref{eq:gap} and \eqref{eq:intermediate} with $d=mz^2$. The block is fixed before sampling. Neither its independence from $\smin(G)$ nor independence of the rounding errors is needed for this bound.

Suppose $t\le\lambda L/\sqrt n$ for a constant $L>0$, and $K^2\ge n$ eventually with $1\le K<n$. Assume that $r_3$ can be made arbitrarily small for all sufficiently large $n$ by taking $C$ large, and that $r_4\to0$ for every fixed $\delta>0$. To see the order of choices, set $(\ell,r,z)=(l,R_0,Z)/\sqrt n$. First take $l$ small and $R_0$ large to control the first three terms. Fix $C\ge\max(1,L/l)$ large enough for $r_3$, then fix $\delta=q/[2(1+2C^2)]$. Take $Z=CL+(R_0+CL)/\delta$. The block term is at most $K^2 e^{1+Z^2/2}2^{-K/2}$, which tends to zero. This proves convergence and vanishing singularity probability. The choice $K=\lceil n^{3/4}\rceil$ will also allow simultaneous control of the two bottom spaces.

\begin{proof}[Proof of Theorem~\ref{thm:fix} and Corollary~\ref{cor:threshold}]
On $T>0.8n^2$, $L<2n$, we have $R/(8n)<c\le R/(0.8n)$. This deterministic interval contains at most two powers of four, since the ratio of its endpoints is $10<16$. We work on the full probability space separately for each candidate $c$ with $\lambda=\sqrt c$. By a union bound we may then use the estimates for the selected scale outside an event of probability tending to zero by \eqref{eq:chi}. Conditioning directly on selection could destroy independence.

Assume the weaker restriction $n\sqrt{\log n}\,u\to0$. For a candidate, unconditional errors are independent, centered by symmetry and bounded by $u/2$. The two-net argument above on the full unit spheres gives $\norm E\le C\sqrt n\,u$ with probability tending to one. Also $\max_{ij}|B_{ij}|\le C\sqrt{\log n/n}$ with high probability. On such rounded matrices, the oscillation of the log density $-x^2/(2c)+\text{constant}$ in any cell of width $u$ is at most $\delta=Cu\sqrt{n\log n}$. The conditional density divided by the uniform density is between $e^{-\delta}$ and $e^\delta$, by comparison with its cell average. In standard normal coordinates, for a cell $(a-w/2,a+w/2]$ with $(|a|+w/2)w\le d\le1$, comparison with the uniform law bounds the absolute displacement of the mean by $dw$ and the absolute change in variance by $2dw^2$. Indeed the density ratio differs from one by at most $2d$, and the squared displacement of the mean is at most $d^2w^2$. Rescaling gives $|U_{ij}|\le C\delta u$ and conditional variance $(u^2/12)(1+O(\delta))$. Hence with $s=u/\sqrt{12}$ and $\beta=u$,
\[
 \norm U/t\le\norm U_F/t\le C\sqrt n\,\delta=o(1).
\]
Equation~\eqref{eq:d} now gives $d=o_{\Prob}(1)$. If $n^{3/2}u$ is bounded, \eqref{eq:budget} applies for every fixed $q$ with high probability, proving the theorem.

If $n^{3/2}u\to0$, then $t/a\to0$ in probability, proving sufficiency. Conversely, a subsequence with $n^{3/2}u\ge\epsilon>0$ has $a/t$ tight. Even without separation the test of $v$ in \eqref{eq:low} gives $\rho\ge(1-d)t/(a+Ct)$ with high probability, including the convention at singularity. This excludes convergence to zero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:float}]
Rounding commutes almost surely with multiplication by a power of two. Work with $A_0=G$ and $B$ its floating-point rounding. Put $v=2^{-b}$ and $s=\gamma v/\sqrt{12}$. The independent unconditional errors have mean zero by symmetry and satisfy $|E_{ij}|\le v|G_{ij}|$, so their sub-Gaussian parameters are at most $Cv$. More precisely, choose odd tie decisions, which do not affect the law. For $X=E_{ij}/v$ symmetry gives $\E e^{tX}=\E\cosh(tX)\le\E\cosh(tG_{ij})=e^{t^2/2}$. The full two-net bound gives $\norm E\le C\sqrt n\,v$ with high probability.

Put $w_{ij}=2^{e(B_{ij})}v\le2|B_{ij}|v$. The cell is centered and has width $w_{ij}$ except when $|B_{ij}|$ is a power of two. These exceptional cells have width at most $w_{ij}$ and total probability at most $Cv$ per entry. Indeed the cell at $2^j$ has width at most $2^{j+1}v$, and the sum of $2^j\exp(-4^j/8)$ over integer $j$ is finite. The negative cells are symmetric. Since $nv=O(1)$, a binomial tail bound and a union bound show that each row and column contains at most $C\log n$ exceptional entries with high probability.

Also $\max|B_{ij}|\le C\sqrt{\log n}$ with high probability. On each ordinary cell the log density varies by at most $Cv B_{ij}^2$, so $|U_{ij}|\le Cv^2(\log n)^{3/2}$ and the conditional variance is $(w_{ij}^2/12)(1+O(v\log n))$. On an exceptional cell both the absolute mean and the standard deviation are at most $Cv\sqrt{\log n}$. Bounding the spectral norm by the geometric mean of the maximum absolute row and column sums gives
\[
 \norm U\le C(nv^2+v)(\log n)^{3/2}=o(\sqrt n\,v).
\]
This row and column estimate matters when $nv$ stays away from zero.

Finally $4^{e(B_{ij})}\le 4(1+v)^2G_{ij}^2$ and $e(B_{ij})\to e(G_{ij})$ almost surely under scalar coupling. Dominated convergence gives means tending to $\gamma^2$. For $Y=4^{e(B_{ij})}/8$ we have $0\le Y\le2G_{ij}^2$, hence $\E e^{Y/8}\le\sqrt2$. The centered exponential bound above applied at $u=d/8192$ bounds the probability of an absolute deviation of a column average of $Y$ by at least $d\in(0,1]$ by $2e^{-nd^2/16384}$. A union bound gives uniform convergence over columns. The exceptional entries contribute at most $C(\log n)^2/n$ to each average. Thus $\theta=o_{\Prob}(1)$ and we may take $\beta=Cv\sqrt{\log n}$ in \eqref{eq:d}. The net terms are $O(n^{-1/8}\log n)$. The comparison now gives $\rho a/t\to1$ in probability, and $a=\smin(A)/\sqrt c$ yields the stated formula.
\end{proof}

\section{The estimates of 1947}\label{sec:1947}

\subsection*{The passage}
Von Neumann and Goldstine end with a forecast. Section 7.8 describes the random input as scaled according to \S7.3 and (7.3$_I$)~\cite[p.~1097]{I}. The order estimates in (7.14$_I$) for its extreme singular values, in their notation, are
\begin{equation}\label{eq:714}
 \lambda_I\sim n^{1/2},\qquad \mu_I\sim 1/n^{1/2},\qquad \lambda_I/\mu_I\sim n .
\end{equation}
Here $\sim$ reproduces their rough scale comparison. We test orders in probability, without interpreting it as convergence to one of the quotient. They allow a factor of ten and use
\begin{equation}\label{eq:714p}
 \lambda_I\le 10n^{1/2},\qquad \mu_I\ge 1/(10n^{1/2}),\qquad \lambda_I/\mu_I\le 10n .
\end{equation}

For the Gaussian ensemble with exact-square scaling, Theorem~\ref{thm:sizes} gives $\smax(A)\asymp_{\Prob}1$ and $\smin(A)\asymp_{\Prob}n^{-1}$. Each printed size is too large by order $\sqrt n$. This common factor cancels exactly in the ratio. The upper safety bound on $\lambda_I$ holds since $\norm A_F^2\le Rn$, but the probability of the lower safety bound on $\mu_I$ tends to zero.

Could von Neumann and Goldstine have meant the matrix before scaling? Rudelson and Vershynin~\cite{RV} cite \S7.8 for the prediction that a random matrix with entries of unit variance has $\smax\asymp_{\Prob}\sqrt n$ and $\smin\asymp_{\Prob}1/\sqrt n$. Edelman~\cite{E88} and Szarek~\cite{Sz} confirmed those orders for standard normal entries.

The authors' own comparison of two estimates for $\lambda_I$ helps resolve the question. In (7.4$_I$) they derive $\lambda_I\ge0.49$ from the scaling rule~\cite[p.~1091]{I}. When discussing the random estimate, they say that $\lambda_I$ is ``likely to be essentially larger than indicated by (7.4$_I$)''~\cite[p.~1098]{I}. They thus compare the random estimate directly with a bound on the scaled matrix. This reading also explains why they insert \eqref{eq:714p} into (7.5$_I'$) and (7.6$_I$), both of which presuppose scaling. Their rule rounds the squares themselves~\cite[\S7.3]{I}. Section~\ref{sec:rates} compares that rule with our exact-square model. We retain the original equation numbers throughout. See also the reprint~\cite{CW}.

\subsection*{The source}
The paper does not specify its random matrices. It credits the estimates to a manuscript by Valentine Bargmann, \emph{Statistical distribution of proper values}, described as work of 1946 to be published elsewhere~\cite[p.~1048, note 24]{I}. We have found no trace of its publication. Edelman could not locate it, and reports that Bargmann and Goldstine told him by telephone in April 1989 that there was probably no such document~\cite[p.~12]{E89}. We cannot say whether the slip was Bargmann's or entered when the scaling clause was added. We test the normal ensemble, which the authors adopt in \S8.1 of the sequel~\cite{II}.

\subsection*{Which part of the forecast survives?}
Let $N=\beta^s$ be the number of grid steps per unit, so that $u=1/N$. In (7.5$_I'$) the authors bound the residual of their computed inverse by
\begin{equation}\label{eq:75}
 36.58\,(\lambda_I/\mu_I)^2\,n^2/N .
\end{equation}
Only the ratio enters. Substitution of $10n$ gives $3658n^4/N$ and a sufficient coefficient $3658^{-1/4}=0.12858\ldots$ for the right side to be below one. The authors explicitly replace the two cases' approximate constants $1500$ and $3500$ by a common $2000$. This gives $2000^{-1/4}=0.14953\ldots$, explaining the approximate $0.15$ in (7.16$'$) and their nominal orders $15$, $50$ and $150$. The fourth-root exponent survives. The coefficient is a forecast. Table~\ref{tab:sim} tests the displayed expressions on the exact-square ensemble. It does not simulate their inversion algorithm.

\begin{table}[ht]
\caption{Scaled normal matrices at the orders and precisions of (7.17) and (7.18) in~\cite{I}. Simulation with $200{,}000$, $40{,}000$ and $8{,}000$ trials. Standard errors are at most half a percentage point. The unscaled probabilities are computed from \eqref{eq:gap}.}\label{tab:sim}
\centering
\begin{tabular}{lrrr}
\toprule
 & $n=15$ & $n=50$ & $n=150$\\
 & $N=10^8$ & $N=10^{10}$ & $N=10^{12}$\\
\midrule
Estimate $\sqrt n$ for $\lambda_I$ & $3.87$ & $7.07$ & $12.25$\\
Median $\smax(A)$ & $0.89$ & $0.85$ & $1.51$\\
\addlinespace
Estimate $1/\sqrt n$ for $\mu_I$ & $0.258$ & $0.141$ & $0.082$\\
Median $\smin(A)$ & $0.0178$ & $0.0048$ & $0.0028$\\
\addlinespace
$\smin\ge1/(10\sqrt n)$, unscaled & $90.2\%$ & $90.1\%$ & $90.0\%$\\
$\smin\ge1/(10\sqrt n)$, scaled & $33.3\%$ & $5.7\%$ & $6.0\%$\\
\addlinespace
$\smax/\smin\le10n$ & $82.1\%$ & $80.9\%$ & $80.5\%$\\
Condition \eqref{eq:72} & $85.2\%$ & $81.9\%$ & $90.6\%$\\
\eqref{eq:72} holds and \eqref{eq:75} is below one & $75.83\%$ & $71.84\%$ & $73.85\%$\\
\bottomrule
\end{tabular}
\end{table}

\subsection*{What does change}
The bound \eqref{eq:75} is proved under condition (7.2$_I$),
\begin{equation}\label{eq:72}
 \mu_I^2\ge 10.5\,n^2/N ,
\end{equation}
which involves the smallest singular value alone. Inserting $\mu_I\ge1/(10\sqrt n)$, the authors conclude in (7.15$'$) that it will usually hold if $n<0.1\,N^{1/3}$. Direct substitution gives the slightly smaller coefficient $1050^{-1/3}\approx0.0983868$.

\begin{corollary}[The exponent in (7.15$'$)]\label{cor:exp}
Put $v=10.5\,n^4/N$. For the scaled matrix $A$ the condition \eqref{eq:72} holds with probability at most $e^{-2v/5}+e^{-n^2/100}$, and fails with probability at most $3\sqrt v+5v+2n\,e^{-3n/20}$. The transition is at $n$ of order $N^{1/4}$.
\end{corollary}

\begin{proof}
Take $x=\sqrt v$ in Theorem~\ref{thm:sizes}(b).
\end{proof}

For twelve decimal digits the strict condition printed in (7.15$'$) admits order $999$. At that order the corollary bounds the probability of \eqref{eq:72} by $0.015250$, less than $1.53\%$.

In comparing (7.15$'$) and (7.16$'$), the authors take account of the coefficients as well as the powers. They call (7.16$'$) more stringent once $N=\beta^s$ reaches about $130$~\cite[p.~1098]{I}. Indeed, the printed cutoffs satisfy
\[
  0.15\,N^{1/4}<0.1\,N^{1/3}
  \quad\Longleftrightarrow\quad N>(3/2)^{12}=129.746337890625.
\]
Corollary~\ref{cor:exp} puts both tests on the fourth-root scale. One can still compare them directly. If \eqref{eq:75} is below one and $\lambda_I\ge0.54$, then \eqref{eq:72} follows directly from $36.58(0.54)^2>10.5$. The latter lower bound on $\lambda_I$ holds with probability tending to one since $\smax(G)/\sqrt n\to2$ and $cn\ge R/4-o_{\Prob}(1)$.

The sequel~\cite[p.~201]{II} takes up \eqref{eq:714} again. Its preliminary test, (9.12) and (9.15$_I$), implies $\mu_I^2\ge84.2\,nu$ (rounding $8/0.095$ down). By Theorem~\ref{thm:sizes}(b) the probability of passing it tends to zero as soon as $n^3u\to\infty$, so the square-root range suggested by (9.18$'$) is too wide. The final estimate there already imposes a cube root and retains its exponent. Appendix~\ref{app} makes two further remarks on the sequel.

\subsection*{Storage and arithmetic}
At $n=150$ and $N=10^{12}$, Theorem~\ref{thm:fix} and the median in Table~\ref{tab:sim} give a residual of about $1.3\cdot10^{-9}$ from storage. The bound \eqref{eq:75} is of order one at the same point. The latter is a worst-case estimate for an algorithm that forms a Gram matrix and hence squares the condition number. Its difference from a typical storage residual cannot measure the arithmetic error incurred by that algorithm.

\section{Exponential rates}\label{sec:rates}

The failure of the safe estimate $\mu_I\ge1/(10\sqrt n)$ can be made precise.

\begin{theorem}\label{thm:rates}
For $0<a<R$, even with the best real multiplier in place of the power of two,
\begin{equation}\label{eq:cap}
 \Prob\{\exists c\ge0:\ cT\le nR,\ cS\ge a\}\le(1-a/R)^{n^2/2-1}.
\end{equation}
Let $p_n=\Prob\{\smin(A)\ge 1/(10\sqrt n)\}$. For $n=q4^j\ge10^4$ with $q\in\{1,2\}$ and $j\ge0$,
\begin{equation}\label{eq:bin}
 e^{-n/(50q)-\sqrt n-1}\le p_n\le e^{-n/(50q)+1}.
\end{equation}
\end{theorem}

\begin{proof}[Proof of \eqref{eq:gap}]
Let $H$ have $n+1$ independent standard normal columns in $\R^n$. For $t\ge0$ put
\[
 V_n(t)=\E_H\int_{\R^n}\exp\bigl(-\tfrac12(t\norm y^2+\norm{H^t y}^2)\bigr)\,dy .
\]
The Wishart density of $GG^t$ on the positive definite cone is proportional to $e^{-\operatorname{tr}(W)/2}\det(W)^{-1/2}$. For $HH^t$ the determinant exponent is zero. Translating $W$ by $tI$ in the survival integral, and writing $\det(HH^t+tI)^{-1/2}$ as a Gaussian integral times $(2\pi)^{-n/2}$, gives
\begin{equation}\label{eq:translate}
 g_n(t)=e^{-nt/2}V_n(t)/V_n(0).
\end{equation}
The boundary has zero mass. Normalization at $t=0$ cancels the density constants.

We evaluate this ratio explicitly. Integration over the columns of $H$ first gives
$\E_H e^{-\norm{H^ty}^2/2}=(1+\norm y^2)^{-(n+1)/2}$. To see the next change of measure, let $Z$ be a scalar standard normal with density $\phi$, and put $m_n=\E|Z|^n$. For $r\ge0$, rescaling $z$ gives
\[
 m_n(1+r)^{-(n+1)/2}=\int_\R |z|^n\phi(z)e^{-rz^2/2}\,dz .
\]
Use $r=\norm y^2$, multiply by $e^{-t\norm y^2/2}$ and integrate in $y$. In the opposite order the Gaussian integral contributes $(2\pi)^{n/2}(z^2+t)^{-n/2}$ for $z\ne0$. At $t=0$ the factor $|z|^n$ cancels. Hence for an independent standard Gaussian vector $Y$,
\[
 \frac{V_n(t)}{V_n(0)}
 =\E\left(\frac{|Z|}{\sqrt{Z^2+t}}\right)^n
 =\E e^{-t\norm Y^2/(2Z^2)}.
\]
For $a>0$, the map $z\mapsto z-a/z$ sends $(0,\infty)$ increasingly onto $\R$. The two terms of its Jacobian $1+a/z^2$ give equal integrals of $\phi(z-a/z)$ by $z\mapsto a/z$ and symmetry. Since $\phi(z)e^{-a^2/(2z^2)}=e^{-a}\phi(z-a/z)$, we get $\E e^{-a^2/(2Z^2)}=e^{-a}$, also true at zero. Take $a=\sqrt t\,\norm Y$ and $X=\norm Y^2$ to obtain \eqref{eq:gap}.

\end{proof}

\begin{proof}[Proof of \eqref{eq:cap}]
The event is $S/T\ge d$ with $d=a/(nR)$. Let $x_i$ be the eigenvalues of $GG^t$ divided by $T$. On the simplex $\sum x_i=1$ their density is proportional to $\prod x_i^{-1/2}\prod_{i<j}|x_i-x_j|$. Put $r=1-nd$ and substitute $x_i=d+ry_i$ in the integral over $\{x_i\ge d\}$. The Jacobian contributes $r^{n-1}$, the differences $r^{n(n-1)/2}$, and $x_i^{-1/2}\le r^{-1/2}y_i^{-1/2}$. Dividing by the full integral gives $r^{n^2/2-1}$.
\end{proof}

For complex normal matrices Edelman~\cite{E92} has the exact law $\Prob\{S/T\ge d\}=(1-nd)^{n^2-1}$. Inequality \eqref{eq:cap} is its elementary counterpart for real matrices. Exact fixed-trace laws appear in \cite{MBL,AV}.

\subsection*{What survives rounded square sums}
For any multiplier $\sqrt c>0$ round $\sqrt c\,G$ to $D$ at step $u$ and each $D_{ij}^2$ to the same grid. Suppose the largest sum of rounded squares along a row or column is at most $R$. Every exact row or column of $D$ has squared length at most $R+nu/2$. The triangle inequality then gives
\[
 cL\le R_u:=\left(\sqrt{R+nu/2}+\sqrt n\,u/2\right)^2,\quad cT\le nR_u .
\]
If also $\smin(D)\ge s>nu/2$, then $cS\ge a_u:=(s-nu/2)^2$ since $\norm{D-\sqrt c\,G}\le nu/2$. Applying the same simplex argument with cap $R_u$, the probability that \emph{any} multiplier passes both tests is at most $(1-a_u/R_u)^{n^2/2-1}$ for $a_u<R_u$. At $n=4096$, $u=2^{-40}$ and $s=1/(10\sqrt n)$ this is below $1.04\cdot10^{-9}$.

If the largest rounded sum is also at least $R/4$, the reverse triangle inequality gives $\sqrt{cL}\ge\sqrt{R/4-nu/2}-\sqrt n\,u/2$ for $nu$ small. Thus when $nu\to0$ all admissible powers of four satisfy $R/4-o(1)\le cL\le R+o(1)$. On the high probability event used in the fixed-point proof, the enlarged candidate interval still has endpoint ratio less than $16$ eventually. The same simultaneous bounds therefore cover any such choice whenever it exists. We make no assertion that the two scale rules always select the same power or that a digital scale passing both tests always exists.

\subsection*{Two subsequences for exact squares}

\begin{proof}[Proof of \eqref{eq:bin}]
Write $t=1/(25q)$ and $M=qL/(4n)$. Relative to the trial value $c=q/(4n)$, which is a power of four, success means $4^\ell M\le0.99$ and $4^\ell S\ge t$ for some integer $\ell$. The trial succeeds if $S\ge t$ and $M\le0.99$. Success with $S<t$ requires $\ell\ge1$. Hence
\begin{equation}\label{eq:sand}
 g_n(t)-\Prob\{M>0.99\}\le p_n\le g_n(t)+\Prob\{M\le0.99/4\}.
\end{equation}
Since $t\le1/25$, $e^{-nt/2-\sqrt n}\le g_n(t)\le e^{-nt/2}$. If $M>0.99$, one of $2n$ squared norms exceeds $1.98n$, an event of probability at most $2ne^{-0.14n}\le e^{-n/20}$ for $n\ge10^4$. If $M\le0.99/4$, then $T\le0.99n^2$, an event of probability at most $e^{n^2/200}(100/99)^{-n^2/2}\le e^{-n^2/40000}$. For $n\ge10^4$ both are small enough for \eqref{eq:sand} to give \eqref{eq:bin}.
\end{proof}

\section{Prior work}\label{sec:prior}

Demmel~\cite{D87,D88} studied the fraction of ill-conditioned inputs on a Frobenius sphere and the relevance of this normalization to an evenly spaced grid. In his discussion of extra working precision, Demmel treats the stored input as exact and sets aside errors made in creating it~\cite[\S6.3, p.~468]{D88}. We isolate the effect of one such error. We round $A$ once to obtain $B$, invert $B$ exactly and measure $\norm{(A-B)B^{-1}}$. Even for a fixed condition number this residual depends on how the rounding error acts on the singular vectors of $B$.

Edelman~\cite{E92} obtained the distribution of $\kappa_D$. Its order $n^{3/2}$ and the order $\sqrt n$ of $\kappa_D/\kappa$ are classical. Theorems~\ref{thm:fix} and~\ref{thm:float} give asymptotic equivalents for deterministic nearest rounding even when the residual stays of constant order. On the same sample, the smallest singular value cancels from their ratio.

Becker and Clancy~\cite{CB} optimize a worst-case least-squares objective with a quantized data matrix. Constantinides et al.~\cite{CDRS} analyze roundoff distributions for probabilistic inputs. Fang and Chen~\cite{FC} model independent relative errors in random matrix computations. Huang and Tikhomirov~\cite{HT} control the growth factor and sufficient precision for Gaussian elimination with partial pivoting. The present observable is the spectral residual of the exact inverse after one input rounding. Independence is derived for the entries inside a product of cells at each deterministic scale. The errors need neither be independent of the stored matrix nor have identically distributed conditional variances.

Edelman's thesis~\cite[pp.~10--13]{E89} reviews the estimates \eqref{eq:714p} for standard normal entries. He finds the ratio of the right order, with $\smax/\smin\le10n$ failing for about $20\%$ of matrices. The scaling clause is not discussed there. Edelman and Rao~\cite{ER} discuss the ratio. Grcar~\cite[\S3.10, pp.~656--658]{Grcar} traces the use of this condition-number estimate in the fourth-root forecast. That argument is insensitive to a common scale factor. The preliminary test \eqref{eq:72} depends on $\mu_I$ alone. The probabilistic framework of Higham and Mary~\cite{HM} treats the accumulation of arithmetic errors under statistical assumptions.

\section{Verification and reproducibility}

The ZIP accompanying this paper at \url{https://doi.org/10.5281/zenodo.25777489} contains the manuscript source, 32 Lean modules, an axiom report and the numerical scripts with their outputs. The PDF embeds an identical copy. The README maps the proofs to the paper and gives commands for reproducing the checks. With Lean~4.28.0 and Mathlib v4.28.0, all 259 audited proofs use only \code{propext}, \code{Classical.choice} and \code{Quot.sound}.

Lean proves the Gaussian bounds \eqref{eq:ds} and \eqref{eq:intermediate} directly, constructs the singular spaces in Lemma~\ref{lem:key} and verifies the deterministic comparison, including invertibility. It also evaluates the integral on the right of \eqref{eq:translate}. Identifying that expression with the survival probability on the left requires the Wishart density argument on paper. The fixed-trace density used in Section~\ref{sec:rates} is also a paper input.

The formal proofs of Theorems~\ref{thm:fix} and~\ref{thm:float} are partial. Given \eqref{eq:translate}, \code{FP.gaussianRisk} proves \eqref{eq:risk}. The limiting argument in \code{FP.gaussianLimit} still requires the bounds on $r_3$ and $r_4$ for the actual rounding cells and random singular spaces. Applying the two-candidate selection argument to the fixed-point scale also remains on paper.

For the tail bound in Appendix~\ref{app}, Lean checks the failure from dimension $1628$ onward for the normalized upper gamma integral. The radial identification and the general gamma estimates used in the $1.922$ repair remain on paper. The numerical experiments are independent of the formal proofs.

\appendix
\section{Two remarks on the 1951 sequel}\label{app}

Section~\ref{sec:1947} traced the effect of the missing $\sqrt n$ factor on the preliminary test in the 1951 sequel~\cite{II}. Here we correct a Gaussian tail bound and give an example that shows why the independence assumption matters. Both results are independent of the storage theorems and leave the practical conclusions of the sequel unchanged.

\subsection*{A constant rounded the wrong way}

Let $g\in\R^n$ have independent $N(0,\tau^2)$ coordinates. On p.~192, (8.13.b), of the sequel~\cite{II} the authors state that
\begin{equation}\label{eq:printed}
 \Prob\{\norm g_2>1.92\,\tau\sqrt n\}<0.21\cdot2^{-n}.
\end{equation}
They obtain it by putting $r=3.70$ in a general bound (8.13.a) with radius $\tau\sqrt{rn}$. But $1.92^2=3.6864$. Rounding the radius down enlarges the tail.

\begin{theorem}\label{thm:tail}
Let $D_n$ be the left side of \eqref{eq:printed} divided by the right side. Then $D_n>1$ for every $n\ge1628$, and $D_n$ grows exponentially. With $1.922$ in place of $1.92$ the inequality \eqref{eq:printed} holds for every $n\ge1$.
\end{theorem}

\begin{proof}
Put $a=n/2$, $r=1.92^2$ and $x=ra$. The probability is $\Gamma(a,x)/\Gamma(a)$. First, at $n=1628$ integration by parts gives $e^{-x}\sum_{j=0}^{813}x^j/j!$. To reproduce an integer certificate put $y=r/4$, $p=\sum_{j=0}^{19}(-y)^j/j!$. Then $0<p<e^{-y}$ by alternating terms, and direct rational evaluation gives
\[
 \frac{100}{21}\,2^{1628}p^{3256}\sum_{j=0}^{813}\frac{x^j}{j!}>1.0012 .
\]
The archive includes this check and a separate Lean certificate for $D_{1628}>1$.

For the step from $n$ to $n+1$, shift the upper gamma integral by $x$ and put
\[
 J_n=\int_0^\infty e^{-y}(1+2y/(rn))^{n/2-1}\,dy .
\]
For $n\ge2$ the integrand is positive and bounded by $e^{-(1-1/r)y}$. It increases with $n$, since for $z=1+2y/(rn)$ the derivative of its logarithm is $\frac12[\log z-(1-2/n)(1-1/z)]\ge0$. The shift gives
\begin{align*}
 2\log D_n={}&n(\log(2r)-r)+(n-2)\log n-2\log\Gamma(n/2)\\
 &+2\log J_n+2\log(2/(0.21r)).
\end{align*}
Cauchy--Schwarz on the gamma integral gives $\Gamma((n+1)/2)^2\le(n/2)\Gamma(n/2)^2$. Thus
\[
 2\log(D_{n+1}/D_n)\ge\log(4r)-r+(n-1)\log(1+1/n)
 >0.004-\frac{2}{n+1}>0.002
\]
for $n\ge1628$, using $\log(4r)>r-1+0.004$ and $\log(1+1/n)\ge1/(n+1)$. This includes odd dimensions and proves exponential growth.

For the repair let $r=1.922^2$. Differentiation shows $\Gamma(a,x)\le x^ae^{-x}/(x-a)$ for $a>0$ and $x>a$. With $\Gamma(a+1)\ge\sqrt{2\pi a}\,(a/e)^a$,
\[
 2^n\,\frac{\Gamma(a,ra)}{\Gamma(a)}\le\frac{(4re^{1-r})^{n/2}}{(r-1)\sqrt{\pi n}} .
\]
Now $4re^{1-r}<1$, so the right side is largest at $n=1$, where it is less than $0.2094$.
\end{proof}

A computation with $50$ digits gives $D_n<1$ for every $n\le1627$. The first observed failure is at $1628$, where the probability is about $10^{-491}$, so the slip has no practical effect. For $r>1$ the asymptotic threshold is the root $r\approx3.6926$ of $4re^{1-r}=1$: the inequality holds for all large $n$ if $r$ is above it and fails for all large $n$ if $r$ is below. Indeed $1\le J_n\le r/(r-1)$ and Stirling gives exponential base $\sqrt{4re^{1-r}}$. The constant $2.72$ in the norm bound (8.9) was also rounded down from $r=3.70$, but $2.72^2/2=3.6992$ stays above the root. On p.~199 the authors use (8.13.a) with $r=4$, where nothing is lost.

\subsection*{Equal rounding errors at condition number one}

The sequel replaces the worst-case bounds of the first paper by probable ones, which treat rounding errors as independent. The following example shows what that assumes. It uses the matrix product of the first paper~\cite[\S3.5 and (6.69)]{I}, which rounds each multiplication separately and then adds exactly. Let $\RN$ be any nearest-grid rule on the real line. Call a division illegal if the divisor vanishes or the exact quotient exceeds one in magnitude.

\begin{theorem}\label{thm:gram}
Let $n\ge2048$ be divisible by eight, let $u=4/n^2$, and let $J$ be the all-ones matrix. For $A=I/2-J/n$ the entries are multiples of $u$ and
\[
 AA^t=I/4,\qquad \widehat G_{ij}=\sum_k\RN(A_{ik}A_{jk}),\qquad \widehat G=I/4-J/n .
\]
The computed matrix $\widehat G$ has the eigenvalue $-3/4$. The matrix $A$ satisfies the scaling condition (7.3$_I$) of~\cite{I}, and the parameter $8nu/\smin(A)^2$ of~\cite{II} is at most $0.095$. The symmetric elimination of~\cite[(6.3)--(6.4)]{I}, applied to $\widehat G$, requires an illegal division while at least two rows remain.
\end{theorem}

\begin{proof}
Since $J^2=nJ$, we have $AA^t=I/4$. Write $n=8l$. In grid units the entries of $A$ are $8l^2-2l$ on the diagonal and $-2l$ elsewhere. The three possible products are $4l^2-2l+\frac14$, $-l+\frac14$ and $\frac14$. Each is rounded down by $u/4$, so every inner product loses $nu/4=1/n$. The scaling and parameter tests read $0.99/4\le1/4-1/n\le0.99$ and $128/n\le0.095$.

Every remaining principal block has the form $I/4-xJ$, starting from $x=1/n$, and one elimination step gives
\begin{equation}\label{eq:step}
 x'=x+\RN\Bigl((-x)\RN\Bigl(\frac{-x}{1/4-x}\Bigr)\Bigr).
\end{equation}
For $1/n\le x\le1/8$ the two roundings cost at most $(1+x)u/2$. Hence $x'-x\ge4x^2-(1+x)u/2\ge\frac74x^2$ and
\[
 \frac1x-\frac1{x'}\ge\frac{7/4}{1+7x/4}\ge\frac75 .
\]
If all $n-1$ steps had $x\le1/8$, the last reciprocal would be at most $n-7(n-1)/5<0$. So $x>1/8$ at some step with at least two rows left. Then $|1/4-x|<x$ and the next division is illegal.
\end{proof}

In exact integer arithmetic the first illegal pivot is the $528$th at $n=2048$ and the $1057$th at $n=4096$. The errors in $\widehat G$ agree in every position, whereas (8.32) of~\cite{II} assumes independent entries. The example lies outside the worst-case hypothesis of~\cite{I}, since $n^2u=4$, and it says nothing about the frequency of breakdown for random input. A dot product accumulated in full precision and rounded once gives $I/4$ exactly. The limits of statistical rounding models have long been recognized, including by the authors. See Higham~\cite{Higham}, Higham and Mary~\cite{HM} and Ipsen and Zhou~\cite{IZ}.

\bigskip\noindent\begin{minipage}{\linewidth}{\footnotesize\textbf{Use of AI tools.} This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.\par}\end{minipage}

\end{document}